\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.2in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[unicode,hidelinks,pdfauthor={},pdfsubject={},pdfkeywords={},pdftitle={Tensor isomorphism among smooth hypersurfaces with one zeta function}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\pol}{\mathcal D}
\newcommand{\fr}[1]{#1^{[p]}}
\newcommand{\ti}{\mathsf{TI}}
\newcommand{\kk}{\overline{k}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\m}{\mathfrak m}
\title{\bfseries Tensor isomorphism among smooth hypersurfaces with one zeta function}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For fixed prime $p$ we reduce isomorphism of ordered three-tensors
over finite extensions of $\F_p$ to abstract isomorphism of smooth
Fano hypersurfaces of degree $p+1$ over $\F_p$. At a given input
format all the outputs have a common zeta function. Even their
functors on finite commutative $\F_p$-algebras are naturally
isomorphic. The binary examples are rational cubics. A marking
can make geometric comparison answer the original finite-field
question. We give an exact formula for the number of lifts of
a tensor comparison over the prime field and a converse polynomial-time
reduction in dimension at least four.

In ambient vector dimension $N$ along an infinite sequence, we also
construct $p^{\Omega_p(N^{p+1})}$ pairwise geometrically nonisomorphic
smooth hypersurfaces with these same arithmetic coincidences and
two complementary planes. The order of the exponent is optimal.
A companion construction gives polynomial maps conjugate as permutations over all finite extensions whose linear conjugacy still encodes tensor isomorphism. The hypersurface equation separates the terms detected by polarization
from those responsible for smoothness and cancellation in the
point counts.
\end{abstract}
\setcounter{tocdepth}{1}
\clearpage\tableofcontents\clearpage

\section{The comparison problem}

How much of the difficulty of comparing two equations remains
if the hypersurfaces are smooth and agree on all finite point
counts? We exhibit one family where the comparison still encodes
arbitrary changes of bases on the three sides of a tensor. The
family has an elementary equation. For four columns of length $n$
and a homogeneous polynomial $P$ of degree $p+1$, put
\begin{align}
 F_P(x,u,y,v)
 &=P(x)+(\fr x)^t u+(\fr x)^t y-(\fr y)^t x \notag\\
 &\hspace{2.8em}+(\fr u)^t v-(\fr v)^t u .
 \label{eq:F}
\end{align}
Here $\fr x$ denotes entrywise $p$th powering. We work over
$k=\F_p$. We write $X_P=V(F_P)\subset\PP^{4n-1}_k$ and take
$n\ge2$, increasing it when necessary to ensure $4n>p+1$.
Throughout, polynomials are formal polynomials, including over
the binary field.

The proof uses two complementary features of \eqref{eq:F}.
All terms after $P$ disappear under full polarization, leaving an
intrinsic quotient on which the original comparisons can be read.
On the other hand, summation over the last two columns constrains
the first two to small subspaces. The coupling $(\fr x)^t u$
then eliminates every contribution that might distinguish the
values of $P$. Omitting this coupling would leave a smooth model
but invalidate that cancellation argument.

\subsection{Inputs and statements}

An instance of $\ti$ consists of two arrays of the same ordered
format over a common explicit finite field $K$. The group
$\GL(A)\times\GL(B)\times\GL(C)$ acts on $A\otimes B\otimes C$
over $K$. The three factors remain distinguished even when their
dimensions coincide. An \emph{original comparison} is a triple
sending the first array to the second. We count actual triples,
including elements of the scalar kernel. Equivalently, we use a
bilinear map $A^*\times B^*\to C$ with the contragredient
coordinates on its two inputs. We require positive dimensions,
since a zero side gives a trivial decision problem.

We use dense tables, with $K=k[T]/(f)$ for a supplied irreducible
polynomial. All reductions are deterministic polynomial-time
many-one reductions on the stated inputs. Their constants can
depend on $p$. Format includes the field presentation and the
dimensions, and excludes the tensor entries. An isomorphism of
varieties is abstract over the specified base field. No marking,
embedding or choice of planes is required to be preserved by the
isomorphisms in the decision problem.

\begin{thm}[Comparison]\label{thm:main}
Fix a prime $p$. From a tensor over an explicit finite extension
$K/k$ one can construct a smooth geometrically integral Fano
hypersurface $X_P$ as in \eqref{eq:F}, of dimension $4n-2$.
The integer $n$ depends only on the format. For two tensors of
the same format the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item There is an original comparison over $K$.
\item The hypersurfaces are isomorphic over $k$.
\item Their formal defining equations agree after a determinant-one
linear substitution over $k$.
\end{enumerate}
The construction can be chosen so that these conditions are
equivalent also to isomorphism over \emph{any} given extension
of $k$, including $\kk$. Each rational isomorphism recovers an
original comparison. Every original comparison has the same
explicit number of rational isomorphisms above it.

Conversely, abstract $k$-isomorphism of smooth hypersurfaces of
degree $p+1$ and dimension at least four reduces to $\ti$ over $k$.
Here the field is fixed. The converse concerns rational isomorphism.
\end{thm}

\begin{thm}[Geometry and arithmetic]\label{thm:arith}
For fixed $p,n$, all the $X_P$ have the same zeta function and
naturally isomorphic functors of points on finite commutative
$k$-algebras. On perfect extension fields their point sets also
admit bijections natural in the field. The deviation from projective
space in the count over $\F_{p^j}$, divided by $p^{j(2n-1)}$,
has period dividing $2p$.

The outputs of Theorem~\ref{thm:main} contain two disjoint
projective $(2n-1)$-planes spanning the ambient space. They are
rational over $k$ for $p=2$. For every $p$ there is a purely
inseparable dominant rational parametrization of degree $p$,
even for arbitrary $P$ in \eqref{eq:F}.
\end{thm}

\begin{thm}[Size of the family]\label{thm:large}
For fixed $p$ and infinitely many $N$, smooth Fano degree-$(p+1)$
hypersurfaces in $\PP^{N-1}_k$ of one common zeta function
represent at least
\[
                 p^{c_p N^{p+1}}
\]
geometric isomorphism classes, for a constant $c_p>0$.
They may all be required to have the two planes and all the
properties of Theorem~\ref{thm:arith}. For $p=2$ these are
rational cubic hypersurfaces. The power $p+1$ of $N$ cannot
be increased for equations of this degree.
\end{thm}

The third theorem will follow directly from a large space of
polynomials. It is independent of the algorithmic encoding.
In contrast, the comparison result requires precise control
of what every similarity of a multilinear form does on several
successive quotients.

\subsection{Context and scope}

Grochow and Qiao developed equivalences between tensors,
groups, algebras and forms and the use of auxiliary blocks to
remove prescribed labels \cite{GQ,GQlinear}. Related restrictions
on multilinear comparisons are studied by Belitskii and Sergeichuk
\cite{BS}. The symmetric-power construction for polynomial comparison in \cite[Section 3]{CF} is particularly relevant to the converse direction here. We give the argument using a single trilinear form with scalar centroid. Average-case comparison has separate hypotheses
\cite{GQT,Li}. The algorithm announced by Qiao and Zhang
\cite{QZ} gives a $q^{O(s)}$ bound for comparison of
$s\times s\times s$ tensors over $\F_q$. Our results are reductions.
They give no unconditional lower bound on decision time.

The distinction between a polynomial and its polarized tensor
matters here. In degree $p+1$ all Frobenius bilinear terms lie
in the kernel of polarization. The geometry of forms entirely
of this type is studied, for instance, by Cheng \cite{Cheng,ChengF}.
Our equations have a varying part outside this kernel. We use
the kernel to change the geometry without changing the multilinear
data. The extension of abstract isomorphisms to projective space
uses the usual Lefschetz theorem for the Picard group
\cite{SGA,Poonen}.

Zeta functions were never expected to be complete isomorphism
invariants. For context on their possible values, see the work
on supersingular curves in \cite{Zeta}. For cubic fourfolds over the binary field, Auel, Kulkarni, Petok and Weinbaum \cite{Census} study the individual isomorphism classes and zeta functions in fixed dimension. Here we require a fixed
hypersurface degree, smoothness, an explicit large family and
the ability to encode comparisons. We give separate proofs of
the point-functor and complexity statements. The restricted
functor in Theorem~\ref{thm:arith} does not include arbitrary
test schemes. An isomorphism of the full functors would give
a scheme isomorphism by Yoneda.

\subsection{Organization}

Sections~\ref{sec:geometry}--\ref{sec:large} treat the geometry,
arithmetic and size assertions. Sections~\ref{sec:diagrams}--\ref{sec:polar}
construct the intrinsic quotient. Section~\ref{sec:reverse}
proves the reductions. Sections~\ref{sec:lifts} and
\ref{sec:counts} determine the rational fibers. We include the
counts to distinguish existence after base extension from
preservation of all geometric maps. Section~\ref{sec:permutation} treats conjugacy of the reordered gradient maps.

\section{Geometry of the four columns}\label{sec:geometry}

\subsection{Smoothness and the projective action}

Differentiating \eqref{eq:F} in column order gives
\[
   \big(\nabla P(x)-\fr y,\ \fr x-\fr v,\ \fr x,\ \fr u\big).
\]
The last two blocks force $x=u=0$ at a common zero. The first
two then force $y=v=0$. This works over $\kk$, so $X_P$ is
smooth. Two distinct positive-degree components in this projective
space would meet, giving a singular point. A repeated component
would likewise give singular points. This proves geometric
integrality. The adjunction formula gives
\[
                 -K_{X_P}=\mathcal O_{X_P}(4n-p-1).
\]
In particular $X_P$ is Fano in the indicated range.

\begin{lem}\label{lem:ambient}
An isomorphism between smooth hypersurfaces of the same degree
at least three and dimension at least four extends uniquely to
a projective transformation. Over a field of definition of the
isomorphism one may choose a matrix with entries in that field.
\end{lem}
\begin{proof}
Over an algebraic closure the hyperplane class generates the
Picard group by \cite[Exp.~XII, Cor.~3.7]{SGA}. The ample
generator is preserved. The restriction of linear forms is the
complete linear system, by the ideal sequence and vanishing of
the intermediate cohomology of twists of the structure sheaf
of projective space. This gives the extension. Uniqueness follows
also because the fixed points of a nonscalar projective linear
map lie in a finite union of proper linear subspaces, which
cannot contain a spanning irreducible hypersurface.

For descent over an arbitrary field one may use the injectivity
of base change on the Picard group in this situation. Indeed if
a line bundle becomes trivial after field extension then its
space of global sections has dimension one by flat base change.
A nonzero section has empty zero locus after extension, hence
before extension. Apply this to the difference of the two
hyperplane bundles. Choosing an isomorphism of them gives the
desired linear map on sections.
\end{proof}

Consequently a comparison of $X_P$ with $X_{P'}$ is given by
an invertible matrix $g$, defined up to scalar, with
\begin{equation}\label{eq:comp}
                 F_{P'}(gw)=cF_P(w),\qquad c\ne0.
\end{equation}
Indeed the degree-$(p+1)$ part of the homogeneous ideal is a
line. The multiplier $c$ belongs to a representative of the
projective class.

\subsection{Two planes and rationality}

Suppose the $x$ coordinates are partitioned into red and blue
ones so that $P$ has bidegree $(p,1)$. Give $u_i,y_i$ the
opposite color from $x_i$ and $v_i$ the same color as $x_i$.
There are $2n$ coordinates of each color. Both pure coordinate
spaces are contained in $X_P$ since every monomial of $F_P$
has bidegree $(p,1)$ or $(1,p)$. Each space is defined over $k$.

Projection to the two color directions gives a rational map to
$\PP^{2n-1}\times\PP^{2n-1}$. On standard affine charts choose
representatives $a,b$ with a designated coordinate one in each.
The point with these directions has the form $[a:t b]$, $t\ne0$.
Its equation is
\[
                   tD(a,b)+t^p E(a,b)=0 .
\]
Both $D$ and $E$ are nonzero polynomials, as is seen from the
two monomials involving $x_i$ and $y_i$. Over $DE\ne0$ the map
is finite \'etale of degree $p-1$, since $t^{p-1}=-D/E$.
In particular for $p=2$ the resulting formula gives a rational
inverse over $k$. The two planes will be visible in our output
coordinates. They need not be intrinsic.

\subsection{A purely inseparable parametrization}

The following argument uses no color assumption. In the chart
$x_1=1$ the equation is monic up to sign in $y_1$ with derivative
one. Thus the other coordinates, omitting $x_1,y_1$, are
algebraically independent and the function field is finite
separable over their rational function field. To see the
independence, the principal ideal generated by a positive-degree
monic polynomial in $y_1$ meets the coefficient ring in zero.
In particular a $p$th root of $x_2$ is absent, since it would
be purely inseparable of degree $p$ over that rational field.

Adjoin $t$ with $t^p=x_2$ and substitute $y_1=b-t y_2$.
The terms in $y_2^p$ cancel. The coefficient of $y_2$ is
$t^{p^2}-t$, which is nonzero at the generic point. We can
therefore solve linearly for $y_2$. The remaining coordinates,
with $t,b$ replacing $x_2,y_1$ and $y_2$ eliminated, generate
a rational field since their number equals the transcendence
degree. This gives the degree-$p$ parametrization.

There is another manifestation of inseparability. Permute the
four output blocks of the affine gradient to obtain
\[
 B_P(x,u,y,v)=
       \big(\fr x,\fr u,\nabla P(x)-\fr y,\fr x-\fr v\big).
\]
Its compositional square is componentwise raising to the power
$p^2$, since the coefficients of $P$ are in the prime field.
Thus the induced projective map is finite and purely inseparable.
Its fibers are finite by the formula for the square and it is
proper. On function fields the intermediate field contains all
$p^2$th powers.

\section{Point counts and the common zeta function}

We give the point counts for arbitrary homogeneous $P$ in
\eqref{eq:F}. The tensors used later play no role in the sum.
Write $K_j=\F_{p^j}$, $Q=p^j$, $g=\gcd(j,2)$ and $e=p^g$.
Define
\[
 \eta_j=\begin{cases}2&p\mid(j/g),\\1&p\nmid(j/g),\end{cases}
 \qquad
 C_j=1+\frac{p-1}{e-1}\big(e^{\eta_j n}-1\big).
\]

\begin{prop}\label{prop:points}
We have
\begin{equation}\label{eq:points}
 |X_P(K_j)|=\frac{Q^{4n-1}-1}{Q-1}+Q^{2n-1} C_j .
\end{equation}
Even the number of affine vectors with any given value of
$F_P$ is independent of $P$.
\end{prop}
\begin{proof}
Fix a nontrivial additive character $\psi$ of $k$ and use the
absolute trace $\Tr$ of $K_j$. For a nonzero $a\in K_j$ consider
\[
 T(a)=\sum_{x,u,y,v}\psi\big(\Tr(aF_P(x,u,y,v))\big).
\]
For each $y$ coordinate the relevant linear functional in a
variable $z$ has the form $\Tr(a b^p z-a b z^p)$, with $b$ the
corresponding coordinate of $x$. The adjoint of Frobenius under
the trace pairing is inverse Frobenius. Thus this functional
vanishes identically exactly when
\begin{equation}\label{eq:small}
                      (a b^p)^p=a b.
\end{equation}
The same condition holds for the $u$ coordinates on summing
over $v$. Together the sums contribute $Q^{2n}$ on the allowed
locus and zero elsewhere.

If only zero satisfies \eqref{eq:small}, this gives $T(a)=Q^{2n}$.
Otherwise let $b_0$ be a nonzero solution. All solutions are
$b_0 E$, where $E=\F_e$ is the fixed field of the square of
Frobenius in $K_j$. This follows by taking ratios in
\eqref{eq:small}. Also $\gamma=a b_0^{p+1}$ lies in $k^\times$.
Indeed $\gamma^p=\gamma$ is equivalent to \eqref{eq:small}
for $b_0\ne0$.

Substitute $x=b_0 X$ and $u=b_0 U$. The phase left after the
sums over $y,v$ is
\[
  \Tr_{E/k}\big((j/g)\gamma (P(X)+(\fr X)^t U)\big).
\]
Here it matters that the coefficients of $P$ are in $k$ and
that its degree is $p+1$. If $p\mid(j/g)$ every term is one.
Otherwise the sum over $U$ vanishes unless $X=0$ by the
nondegenerate trace pairing on $E$. At $X=0$ the contribution
is $e^n$. We obtain $T(a)=Q^{2n}e^{\eta_j n}$ in the case
with a nonzero solution.

For each nonzero $b_0$ exactly $p-1$ multipliers $a$ work since
$a b_0^{p+1}\in k^\times$. Each such $a$ is counted $e-1$
times. Thus there are $(Q-1)(p-1)/(e-1)$ eligible multipliers.
Using $T(0)=Q^{4n}$, the number of affine zeroes is
\[
 \frac1Q\sum_{a\in K_j}T(a)=Q^{4n-1}+(Q-1)Q^{2n-1} C_j .
\]
Remove the origin and divide by $Q-1$. The final assertion
follows by inserting the factor $\psi(-\Tr(a b))$ in this sum
to count vectors of value $b$.
\end{proof}

\subsection{Dependence on the extension degree}

For odd $p$, parity fixes $g$ and divisibility by $p$ decides
the other case. For $p=2$, the three possibilities are $j$
odd, $j$ twice an odd number, and $4\mid j$. Thus $C_j$ depends
only on $\gcd(j,2p)$. For example, in the binary case its values
in these three cases are respectively
\[
             2^n,\qquad \frac{4^n+2}{3},\qquad
             \frac{4^{2n}+2}{3}.
\]
For all $p$ at $2p\mid j$ we get $C_j=(p^{4n}+p)/(p+1)$.

Let $\mu$ be the arithmetic M\"obius function. Put
\[
        b_s=\frac1s\sum_{d\mid s}\mu(s/d)C_d
                  \qquad(s\mid 2p).
\]
Using $C_j=\sum_{s\mid\gcd(j,2p)}s b_s$ and taking formal
logarithms gives
\begin{align*}
 Z(X_P,T)
 &=\exp\left(\sum_{j\ge1}|X_P(K_j)|T^j/j\right)\\
 &=\prod_{i=0}^{4n-2}(1-p^i T)^{-1}
   \prod_{s\mid 2p}\big(1-(p^{2n-1}T)^s\big)^{-b_s}.
\end{align*}
The derivation requires only operations on series over the
rationals. It does not require a choice of Frobenius eigenbasis.

\section{What restricted functors of points can detect}

We first explain a general reason why passage to all finite
rings can add less information than one might expect. We then
construct explicit comparisons on perfect fields even when
they are infinite.

\begin{prop}\label{prop:formal}
Let $Y,Y'$ be smooth separated schemes of finite type of the
same pure dimension $a$ over a finite field $k$. Their zeta
functions agree if and only if their functors of points on
finite commutative unital $k$-algebras are naturally isomorphic.
\end{prop}
\begin{proof}
The reverse implication follows by evaluating on all finite
extensions. Conversely the point counts over the extensions
determine the numbers of closed points of every degree. A
closed point of degree $d$ contributes $d$ points to a field
of degree $j$ if $d\mid j$ and none otherwise. Matching closed
points of each degree and choosing isomorphisms between the
corresponding residue fields therefore gives a bijection natural
on all finite extension fields.

For each closed point $s$ choose an \'etale coordinate map
from an open neighborhood to affine $a$-space over $k$. Such
coordinates exist by smoothness. More explicitly, differentials
of regular functions generate the module of differentials. Pick
$a$ of them forming a basis at $s$, then shrink the open so
that the coordinate map is \'etale by the Jacobian criterion.
Make this choice once for the closed point, independently of
the embedding of its residue field.

Let $R$ be a finite local $k$-algebra with residue field $L$
and maximal ideal $\m$. There is a canonical section $L\to R$
of the residue map. Each element of $L$ lifts uniquely to a
root of $t^{|L|}-t$ because its derivative is $-1$ and $\m$
is nilpotent. The roots form a field by additivity and
multiplicativity of the power map and bijectivity of reduction
on the roots. The section is a $k$-map and is natural under
local maps since the degree of the source residue field divides
the degree of the target residue field.

An $L$-point over $s$ lifts to an $R$-point in the chosen open
neighborhood. All its lifts are parametrized by $\m^a$,
by subtracting the section of the residue coordinates from
the affine coordinates. Indeed the \'etale lifting property
gives exactly one point for each such lift in affine space.
Equivalently one solves with an invertible Jacobian over the
successive square-zero layers of $\m$. Match the residue
points and retain this tuple on the target. Naturality follows
from the fixed coordinates at $s$, the unique residue sections
and uniqueness in the lifting property.

Every finite commutative ring is a finite product of local
rings. A unital map from a product to a nonzero local ring
factors through exactly one projection, by considering the
idempotents. Maps between finite local rings preserve maximal
ideals because these ideals consist of nilpotents. The local
bijections thus extend naturally to all finite rings. If the
zero ring is included both functors take the singleton value
there.
\end{proof}

In particular for a local ring as above the count for $X_P$
is the expression in \eqref{eq:points} for $L$ multiplied by
$|\m|^{4n-2}$. The isomorphisms in Proposition~\ref{prop:formal}
usually involve choices. They need not arise from regular maps
of varieties.

\subsection{An explicit natural bijection on perfect fields}

Let $L$ be any perfect extension of $k$ and put $\Delta=P-P'$.
We construct a degree-one homogeneous bijection of the ambient
vectors taking the value of $F_P$ to the same value of $F_{P'}$.
It leaves $x$ fixed. At $x=0$ it is the identity. Elsewhere
write $z=x^{[1/p]}$, using unique inverse Frobenius.

First suppose $\fr x$ and $z$ are independent. Choose the
lexicographically first pair of coordinates giving a nonzero
two-by-two minor. On this pair solve for $d$, zero off the
pair, with
\[
                 (\fr x)^t d=\Delta(x),\qquad z^t d=0 .
\]
Replace $y$ by $y+d$. The second equation gives
$x^t\fr d=0$, while the first adds the required difference.
Uniqueness on the chosen pair shows that replacing $x$ by
$\lambda x$ scales $d$ by $\lambda$ for every nonzero $\lambda$.

Otherwise write $x=\lambda a$, taking $\lambda=x_i$ at the
first nonzero coordinate. Since $a_i=1$, dependence implies
$a^{[p^2]}=a$. Put $h=\Delta(a)$, so $h^{p^2}=h$. Make the
two substitutions
\[
            u_i\longmapsto u_i+\lambda h,\qquad
            y_i\longmapsto y_i-h^p v_i.
\]
The $u,v$ skew terms change by
$\lambda^p h^p v_i-\lambda h v_i^p$ and the $x,y$ skew terms
change by their negative. The remaining change from the
coupling is $\lambda^{p+1}h=\Delta(x)$ as required.

These cases are stable under every field embedding over $k$.
The inverse is obtained by exchanging $P$ and $P'$. The maps
descend to projective points and are natural on perfect fields.
In particular we may use these bijections on finite fields in
the lifting proof just given. This completes the point-functor
assertions of Theorem~\ref{thm:arith}.

\section{Size of a single arithmetic family}\label{sec:large}

Counting the action of $\GL_N(k)$ would bound the number of
rational comparisons only. For geometric isomorphism, the
substituting matrix can have entries in any finite extension.
We use interpolation to bound the number of prime-field
coefficient vectors on one geometric orbit.

\begin{lem}\label{lem:grid}
Let $f: \kk^b\to\kk^M$ be polynomial of total degree at most
$D$ in each output component. Then
\[
      \big|f(\kk^b)\cap k^M\big|
            \le {b+D(p-1)M\choose b}.
\]
\end{lem}
\begin{proof}
For each $w$ in the intersection choose a preimage $s_w$.
The polynomials
\[
           \prod_{i=1}^M\big(1-(f_i(s)-w_i)^{p-1}\big)
\]
are one at $s_w$ and zero at all other selected preimages.
They are linearly independent over $\kk$ and have degree at
most $D(p-1)M$. Count monomials in $b$ variables.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Choose $n=2l$ and $N=4n=8l$. Allow the full space of
polynomials $P$ of bidegree $(p,1)$ in two blocks of $l$
variables. Its dimension is
\[
                  M=l{l+p-1\choose p}.
\]
There are $p^M$ distinct normalized equations since the other
terms are fixed. All admit the planes and parametrizations of
Section~\ref{sec:geometry} and have the same zeta function and
restricted point functors.

Fix one of these equations $F$. Map a matrix $g$ and scalar
$\lambda$ to the $M$ coefficients of the chosen pure $x$
monomials of $\lambda F(gw)$. This polynomial map has
$b=N^2+1$ parameters and degree at most $p+2$.
By Lemma~\ref{lem:ambient}, all members of its geometric
isomorphism class in our list occur in this image. Each is
uniquely specified in the list by the $M$ projected coefficients.
Allowing singular matrices in Lemma~\ref{lem:grid} can only
increase the bound. Hence the number of classes is at least
\[
   \frac{p^M}{{N^2+1+(p+2)(p-1)M\choose N^2+1}}
                   \ \ge\ p^{M-O_p(N^2\log N)} .
\]
Since $M$ has order $N^{p+1}$ this proves the lower bound.
Counting all degree-$(p+1)$ forms in $N$ variables gives the
matching order of the exponent.
\end{proof}

The exponent here comes from the freedom to vary all bidegree
coefficients. The coding of a tensor below occupies a smaller
part of the family. The size result does not depend on the
injectivity of any tensor encoding.

\section{From diagrams to a cubic with named summands}\label{sec:diagrams}

We turn to the encoding needed for Theorem~\ref{thm:main}.
The input to the next construction is a finite list of based
vector spaces over $k$, together with named linear maps, named
bilinear maps and specified vectors. An isomorphism of two such
diagrams is a choice of invertible map on each space preserving
each named datum. Both diagrams have the same names, dimensions
and arrow types. A zero map is retained. If a space has dimension
zero all incident maps with this space as input or output are
forced zero and can be omitted. One can always include an
auxiliary line with a prescribed nonzero vector.

\subsection{Scalar restriction and descent}

For a tensor over $K=k[T]/(f)$ use its bilinear presentation.
Restrict scalars to $k$ and include multiplication by the residue
of $T$ as a named endomorphism at each space. A $k$-linear
comparison commuting with this endomorphism commutes with every
element of $K$. This is exactly $K$-linearity. Conversely all $K$-linear
comparisons give the required $k$-linear maps and the bilinear
tables are unchanged as functions. The correspondence is
one-to-one. Polynomial basis arithmetic makes all these tables
available at polynomial cost in the dense input length.

An optional operation on an initial $k$-diagram enforces rational
comparison even after base extension. For each initial vertex $V$
include the vertices $\Sym^j V$, $2\le j\le p$, and the maps
\[
           V\times\Sym^{j-1}V\longrightarrow\Sym^j V
\]
given by multiplication, with $\Sym^1 V=V$. Include also the
linear arrow
\begin{equation}\label{eq:mark}
          V\longrightarrow\Sym^p V,\qquad e_i\longmapsto e_i^p
\end{equation}
in the given basis. Under extension of the base field the arrow
in \eqref{eq:mark} is extended \emph{linearly}.

\begin{lem}[Frobenius marking]\label{lem:mark}
Over any extension field of $k$, comparisons of the enlarged
diagram correspond bijectively to $k$-comparisons of the original
diagram.
\end{lem}
\begin{proof}
The images of each multiplication span the target. Thus a
comparison with initial matrix $g$ must use $\Sym^j g$ at level
$j$. The comparison square for \eqref{eq:mark} on $e_i$ says
\[
                 \sum_l g_{li}^p e_l^p
                        =\sum_l g_{li} e_l^p .
\]
The monomials on display are independent and the fixed elements
of $z\mapsto z^p$ in any such field are precisely $k$.
Conversely these equations hold for every $k$-comparison, whose
extension to the new vertices is forced.
\end{proof}

The dimension cost of the marking is polynomial for fixed $p$,
since $\dim\Sym^j V=\binom{\dim V+j-1}{j}$. The extra vertices
will be encoded as ordinary parts of the equation. There is no
external requirement that a variety isomorphism respect them.

\subsection{A list of trilinear tables}

A \emph{slot} in this section is a named summand of
$U=\bigoplus_{i=1}^r U_i$. We construct a homogeneous cubic $t$
as a sum of trilinear tables on triples of distinct slots.
We describe all choices in a fixed order depending only on
the format. The distinction between two copies of the same
vector space is part of the list of slots.

\begin{enumerate}
\item For each vertex $V$ include primal and dual slots $V,V^*$.
Give the pairing between them its own scalar slot, multiplying
the pairing by that scalar coordinate to obtain a cubic term.

\item Use a new copy of the primal and dual pair for every
occurrence of a vertex in an arrow or prescribed vector. Include
its own evaluation term as above. Also pair the new primal with
the original dual using another fresh scalar slot. These
identities will force the copies to transform in the same way.

\item For a bilinear arrow $b$ use the term $\phi(b(x,y))$,
where $x,y$ use the input copies and $\phi$ the dual of the
output copy. For a linear arrow use $\phi(b(x))$ times a fresh
scalar slot. For a prescribed vector $w$ use $\phi(w)$ times
two fresh scalar slots. Repeated inputs always use distinct
copies.

\item Color every primal and every scalar so far red, and every
dual blue. Pad the number of red scalar slots to at least three,
and introduce a single blue scalar slot. Include the product of
every unordered pair of distinct red scalar coordinates with
this blue coordinate. Denote all scalar slots at this point by
$L_1,\ldots,L_m$.

\item For each $L_j$ introduce private lines $P_j,Q_j$ and
include the product of these three coordinates. For a red
$L_j$ take one private line red and one blue. For a blue $L_j$
take both red. Private lines are separate from the list of
scalar slots.
\end{enumerate}

Thus every product uses two red and one blue slot. Even when
all the original arrows vanish the evaluations, scalar triples
and private products remain present.

For a form $f$ of degree $a$, define its full polarization
without divisions by
\[
 \pol_a f(v_1,\ldots,v_a)
       =[t_1\cdots t_a]\,f\left(\sum_{i=1}^a t_i v_i\right).
\]
This is symmetric multilinear in every characteristic. For a
multilinear form its radical is the space of vectors giving an
identically zero contraction in the first argument. For
symmetric forms the choice of argument does not matter.
A similarity $g$ from $S$ to $S'$ of multiplier $c$ means
$S'(gv_1,\ldots,gv_a)=cS(v_1,\ldots,v_a)$ with $g$ invertible
and $c$ nonzero.

\begin{lem}\label{lem:slots}
The form $\tau=\pol_3 t$ has zero radical. Each slot can be
tested by a pair of other slots so that the contraction on
that pair detects only the tested component and detects
it injectively. A slot-preserving similarity of $\tau$ with
$\tau'$ determines a diagram comparison after dividing all
red maps by one scalar $\lambda$ and all blue maps by one
scalar $\mu$. Its multiplier is $\lambda^2\mu$.

Conversely each diagram comparison lifts to such similarities
carrying the cubic polynomial to the same multiple. Over $k$
there are $(p-1)^{m+1}$ lifts per diagram comparison after
normalizing $\lambda=1$.
\end{lem}
\begin{proof}
All unordered supports of the trilinear tables are different.
Restriction of $\tau$ to the indicated slots in the chosen
order recovers a table with coefficient one. For $L_j$ test
on its two private lines. For a private line use $L_j$ and
the other private line. For a primal or dual slot test on
the opposite slot and the scalar used for their own evaluation.
That scalar is unique to that evaluation among terms involving
the opposite slot. These tests give the stated injectivity.

Write $\lambda_j$ for the multipliers on the red scalar slots
and $\mu$ for the multiplier on the blue scalar slot. For all
distinct red indices $i,j$ we have $\lambda_i\lambda_j\mu=c$.
With at least three indices, comparison with one common index
shows that all red multipliers equal some $\lambda$. Dividing
each slot map as indicated removes the factor $c$ from every
term. The normalized scalar maps are identities. The evaluation
terms force contragredient duals and equality of the copy maps.
The remaining equations are exactly the prescribed diagrams.
Every pair of private lines has one independent scalar, with
the other its inverse in the divided maps. All choices work
term by term for the polynomial, even in characteristics two
and three. Global scalar multiplication allows one and only
one representative with $\lambda=1$. This leaves the choice of
the blue scalar and the $m$ private parameters.
\end{proof}

\section{Making the summands intrinsic}\label{sec:polar}

The cubic we next construct will be used twice. Its polarization
carries the comparison data on the forward reduction. As a
three-tensor in its own right it also provides a short proof
of the reverse reduction.

\subsection{Separation by contraction ranks}

Write $d_i=\dim U_i$, $d=\sum_i d_i$ and select
\[
 L=10(d+r+p+1),\qquad M_i=2L(r+i),\qquad z_i=M_i-2d_i.
\]
For each slot introduce
\[
           H_i=U_i\oplus Z_i\oplus U_i^\vee,
           \qquad\dim Z_i=z_i .
\]
The last summand is a fresh dual, unrelated to the dual slots
in the preceding section. On $H_i$ put the split quadratic
form $Q_i$ pairing $U_i$ with $U_i^\vee$ and pairing the two
halves of $Z_i$. Write $B_i$ for its nondegenerate bilinear
polar form. In characteristic two $B_i$ is alternating.
Extend it by zero on the other summands of $H=\bigoplus_i H_i$.

Let $E$ have basis $e_1,\ldots,e_r$ and coordinates $a_i$.
Put $W=E\oplus H$ and let $\pi:H\to U$ be the projection onto
the first summands. Define
\begin{equation}\label{eq:cubic}
       C(a,h)=\sum_{i=1}^r a_i Q_i(h_i)+t(\pi h),
                  \qquad S=\pol_3 C .
\end{equation}
Color the axes of $E$ red, the fresh duals opposite their slots
and the two halves of each padding space red and blue. This
makes $C$ of bidegree $(2,1)$.

\begin{prop}\label{prop:intrinsic}
The form $S$ has trivial radical and is nonzero on every
hyperplane, meaning that its restriction to the third tensor
power of the hyperplane is nonzero. Every similarity of $S$
with $S'$ preserves $H$ and induces a diagonal map on $W/H$.
On an intrinsic quotient of $H$ it induces a slot-preserving
similarity of $\tau$ with $\tau'$ of the same multiplier.
Conversely each such slot map lifts to a polynomial similarity
of $C$ with $C'$.
\end{prop}
\begin{proof}
Contract $S$ by $(a,h)$ and restrict the two remaining arguments
to $H$. This gives $\sum_i a_i B_i$ plus a form factoring
through $U$. The latter has rank at most $d$. Adjoining the
rows and columns of $E$ changes rank by at most $2r$.
Consequently
\[
 \left|\rank S((a,h),-,-)-\sum_{a_i\ne0}M_i\right|\le d+2r .
\]
The intervals for empty and singleton supports are disjoint
from one another and from every larger support. Indeed consecutive
$M_i$ differ by $2L$ and $2M_1-M_r=4L$. This recovers $H$ and
each axis of the quotient. A radical vector lies in $H$ and
testing with $e_i,H_i$ gives zero in each component. If the
restriction to some hyperplane vanished, contraction by any
vector of that hyperplane would have rank at most two. The
rank intervals would put the entire hyperplane in $H$, which
has codimension $r>1$.

On $H$ the radical of the restricted cubic tensor is
\[
 R=\ker\pi=\bigoplus_i R_i,\qquad R_i=Z_i\oplus U_i^\vee
\]
by Lemma~\ref{lem:slots}. For each quotient axis take a lift
and contract on $R\times H$. This gives $B_i$ there up to
nonzero scale, independently of the lift. Within $R$, the
intersection of the left kernels for all other axes is $R_i$.
The radical of the induced pairing on $R_i$ is $U_i^\vee$.
Its pairing with $H$ detects exactly the projection onto
$U_i$. The kernels of all these projections individually
are therefore intrinsic. Intersecting the others on $H/R$
recovers the individual slots. Restriction of $S$ to $H$
then gives the claimed similarity on $H/R$.

Conversely lift $g_i$ on $U_i$ by the identity on $Z_i$ and
$g_i^{-t}$ on the fresh dual. Scale each axis by the common
multiplier $c$. Each $Q_i$ is preserved, while $t$ has
multiplier $c$ by Lemma~\ref{lem:slots}. This gives the
polynomial similarity.
\end{proof}

\subsection{Raising the degree}

For $p=2$ use the space $W$ and set $P=C$. For $p\ge3$
adjoin a red scalar coordinate $s$ and set
\[
                  P(s,w)=s^{p-2}C(w).
\]
Write $V$ for the resulting space, $n=\dim V$, and
$S_P=\pol_{p+1}P$. The bidegree is $(p,1)$ in both cases.

\begin{lem}\label{lem:power}
The radical of $S_P$ is zero. For $p\ge3$ every similarity
of $S_P$ with $S_{P'}$ has the form
$(s,w)\mapsto(\beta s,g w)$ where $g$ is a similarity of
$S$ with $S'$ and $\beta\ne0$. Conversely all these maps
work, with multiplier $\beta^{p-2}$ times that of $g$.
\end{lem}
\begin{proof}
The binary assertion is Proposition~\ref{prop:intrinsic}.
For odd $p$, the only nonzero distribution of pure arguments
has $p-2$ scalar arguments and three $W$ arguments. On scalar
basis vectors and these three vectors it gives $(p-2)!\,S$,
with invertible factorial. Testing separately for the two
components gives the zero radical.

The hyperplane $W$ has zero restriction. If another hyperplane
also had zero restriction, take in it a vector with nonzero
scalar coordinate. Repeat this vector $p-2$ times and take
three vectors in the intersection with $W$. This would force
$S$ to vanish on a hyperplane of $W$, a contradiction.
Thus a similarity has form $(\beta s,gw+s b)$. Testing on
$p-1$ scalar basis vectors and two vectors of $W$ gives
\[
           (p-1)!\,\beta^{p-2} S'(b,g-,g-)=0 .
\]
The scalar factor is invertible, and $b=0$. The remaining
assertions follow by testing the only nonzero distribution.
\end{proof}

This is why the degree is raised by $p-2$ and why the argument
needs no division by $(p+1)!$. In particular for $p=3$ the
construction uses just one additional scalar coordinate.

\section{The two reductions}\label{sec:reverse}

\subsection{Recovering the tensor from the hypersurface}

If $w=(x,u,y,v)$ the full polarization of $F_P$ on $p+1$
arguments is $S_P$ applied to their $x$ components. Indeed
in a term of the form $w_i^p w_j$, additivity of the $p$th
power prevents any coefficient involving $p+1$ distinct
argument variables. By Lemma~\ref{lem:power} the radical of
this polarization is precisely $x=0$.

Now take an abstract isomorphism. By Lemma~\ref{lem:ambient}
it has a representative $g$ as in \eqref{eq:comp}. Polarizing
shows that $g$ preserves the subspace $x=0$ and so has
$x'=Ax$ with $A$ an invertible similarity of the polarized
forms of multiplier $c$. Lemma~\ref{lem:power} yields a
similarity of the cubic tensors. Proposition~\ref{prop:intrinsic}
then yields the individual slot maps. Lemma~\ref{lem:slots}
recovers the comparison of diagrams. All the quotients used
here are given in the construction, so reading the maps from
a matrix representative requires just linear algebra and
normalization by nonzero scalars. Multiplying the representative
by a common scalar leaves the decoded comparison unchanged.

Over $k$ this comparison gives the original $K$-linear maps
by scalar restriction. With \eqref{eq:mark}, the same holds
for a comparison over an arbitrary extension, by
Lemma~\ref{lem:mark}. We do not need the entire projective
matrix to be rational in that case.

Conversely take an original comparison. At the diagram and
slot stages take all auxiliary scalar parameters equal to one.
Use the lift in Proposition~\ref{prop:intrinsic}, and for odd
$p$ take $\beta=1$. This gives a matrix over $k$ with
$P'(Ax)=P(x)$ as formal polynomials. The ambient substitution
\begin{equation}\label{eq:easy}
           (x,u,y,v)\longmapsto(Ax,A^{-t}u,A^{-t}y,Av)
\end{equation}
has determinant one and gives equality of the equations,
because $\fr A=A$. This substitution respects the two color
spaces separately. In particular the decision reduction would
still work if these particular planes were named and comparison
were required to carry them to their counterparts.

The determinant in \eqref{eq:easy} is always one because the
two determinants and their two inverses cancel. This says
nothing about prescribed determinants of the three original
comparison matrices. Those matrices are read from subquotients
of the transformation.

\subsection{An ordinary tensor for comparison of diagrams}

For completeness we prove the converse without assuming a
packing theorem for diagrams. It is essential here that ordinary
three-tensor comparison permits three unrelated changes of
basis. We show that the specific cubic tensor in
\eqref{eq:cubic} already prevents extra identifications.

For a trilinear form $S$ define its centroid to consist of
endomorphisms $D$ such that
\[
 S(Dv,w,z)=S(v,Dw,z)=S(v,w,Dz)
\]
for all triples. Symmetry implies that equality between the
first two expressions alone suffices, by renaming the arguments.

\begin{lem}\label{lem:centroid}
Over any extension field, the centroid of the tensor $S$ of
\eqref{eq:cubic} consists of scalars.
\end{lem}
\begin{proof}
Move $D$ between the first and third places in $(e_i,e_j,v)$
with $v\in H$. The expression with $Dv$ vanishes, so
$B_j((De_i)_{H_j},v_j)=0$ for every $j$, including $j=i$.
Thus $D$ maps $E$ into $E$. On $e_i,H_j,H_j$ for $j\ne i$
the same identity eliminates the $e_j$ component of $De_i$.
Write $De_i=c_i e_i$.

Testing on $e_i,H,H$ shows that the $H_i$ component of $Dv$
for $v\in H$ is $c_i v_i$. For $v\in H_j$ and $w,z\in H_i$
with $i\ne j$, moving $D$ between $v$ and $w$ now eliminates
the $e_i$ coefficient in $Dv$. In fact the term from
$t$ vanishes whenever two arguments occupy the same slot,
and the component from $Dw$ in $E$ would pair two different
blocks. For $v,w,z\in H_i$ the remaining coefficient $\ell_i$
satisfies
\[
       \ell_i(v) B_i(w,z)=\ell_i(w) B_i(v,z).
\]
If $\ell_i\ne0$, substituting $v$ outside its kernel puts the
whole kernel in the radical of $B_i$, impossible as $M_i>1$.
There is no component left in $E$.

Every nonzero table on a triple of distinct slots now equates
the corresponding three scalars. The scalar triples connect
all scalar slots. Each evaluation connects both a primal and a
dual to one of these, and the private products connect the
private lines as well. Thus all $c_i$ coincide independently
of the given arrows.
\end{proof}

\begin{prop}\label{prop:packing}
Two diagrams of the same format are isomorphic if and only if
their tensors $S$ are equivalent under independent invertible
changes on the three arguments.
\end{prop}
\begin{proof}
One direction follows by taking a single lift with multiplier
one in all three places. Conversely suppose
\[
                      S'(Av,Bw,Cz)=S(v,w,z)
\]
with invertible $A,B,C$. Set $T(v,w,z)=S'(Av,Aw,Az)$,
$D=A^{-1}B$ and $D'=A^{-1}C$. Symmetry in the first two
places of $T(v,Dw,D'z)$ and surjectivity of $D'$ give
$T(v,Dw,z)=T(Dv,w,z)$. The centroid of $T$ is conjugate to
that of $S'$, hence scalar by Lemma~\ref{lem:centroid}.
The same reasoning with the first and third places and surjectivity
of $D$ shows $D'$ is scalar. We have obtained a single
similarity, so Proposition~\ref{prop:intrinsic} and
Lemma~\ref{lem:slots} recover the diagram.
\end{proof}

\subsection{Encoding the line of equations in the symmetric algebra}

For arbitrary smooth hypersurfaces of degree $p+1$ in the stated
dimension, Lemma~\ref{lem:ambient} reduces isomorphism to
carrying the line of one equation to the line of the other.
Let $V_0$ be the space of linear coordinate functions. Include
$V_0$ and the spaces $\Sym^j V_0$ through degree $p+1$ with
their multiplication maps. Include an additional line with
a linear injection whose image is the line spanned by the
equation. This last line has a free change of basis. The
multiplication maps force the symmetric powers of the initial
matrix, just as in Lemma~\ref{lem:mark}, but no Frobenius
arrow is included. Thus the diagram question is exactly
equivalence of the equations up to a nonzero scalar.
Proposition~\ref{prop:packing} gives a single ordinary
three-tensor problem over $k$.

This argument uses the entire equation in the symmetric algebra.
Polarizing an arbitrary input hypersurface in the reverse
reduction would discard terms that the equivalence must respect.
It is only on the special forward family that polarization alone
suffices to recover the original comparison problem.

\subsection{Sizes and conventions}

A dimension-$s$ vertex contributes at most
$\binom{s+p}{p+1}$ monomials in the largest required symmetric
power, up to the trivial case $s=1$. The tables of multiplication
are obtained by concatenating monomials. The number of slots
and the sum $d$ of their dimensions are polynomial in the input
length for fixed $p$. Each $M_i$ is at most $4Lr$, so
\[
                    \dim W\le r+4Lr^2 .
\]
All subsequent expansions have fixed degree. In particular,
the dense output coefficient list has polynomial length.
For a single tensor over $k$ without \eqref{eq:mark}, the
number of slots is bounded independently of the three side
dimensions and $n$ is linear in their sum up to an additive
constant depending on $p$. No basis adapted to an unknown
support is used. Zero tensors have the same format as every
other tensor of those dimensions.

This proves the decision statements of Theorem~\ref{thm:main}
and supplies the bidegree needed in Theorem~\ref{thm:arith}.
In particular rational isomorphism for the promised smooth
rational cubics over $\F_2$ has the same many-one degree as
ordinary $\ti$ over $\F_2$. Recognition of rationality on
arbitrary inputs is unnecessary.

\section{All similarities of the cubic tensor}\label{sec:lifts}

We count comparisons over the prime field. This requires a
description of the auxiliary freedoms left after passing to
the intrinsic quotients. The following distinction is useful.
A similarity of a polarized tensor need not itself preserve
the polynomial up to scale. In Section~\ref{sec:counts} we
prove that the missing terms always lift in the four-column
equation.

\subsection{Location of the axis shifts}

For a similarity of $S,S'$ with multiplier $c$ write $h$ for
its restriction to $H$ and write the image of $e_i$ as
\[
                  \delta_i e_i+b_i,\qquad
                  \delta_i\in k^\times,\quad b_i\in H .
\]
The map $h$ takes $R_i$ onto $R_i$ and induces a prescribed
map $g_i$ on each slot. First we show
\begin{equation}\label{eq:shifts}
 h H_i=H_i,\qquad b_i\in R_i,\qquad
                  b_i=0\quad\text{if }p\ne2 .
\end{equation}
It is important not to assume the first equality when examining
the shifts.

For $v\in R_i$ and $w\in H$, the comparison on $(e_i,v,w)$
gives
\[
                   \delta_i B_i(hv,hw)=c B_i(v,w).
\]
Since $hR_i=R_i$, the $H_i$ component of $hH_j$ is contained
in $U_i^\vee$ when $j\ne i$, by taking the orthogonal
complement of $R_i$ within $H_i$. This holds for the inverse
as well.

To test $b_i$ choose two distinct slots $j,k$ different from
$i$, specifically the private testing pair for slot $i$ in
Lemma~\ref{lem:slots}. Take $hv,hw$ supported on $H_j,H_k$
respectively. The $H_i$ components of $v,w$ belong to the
totally isotropic $U_i^\vee$ by the preceding observation.
Testing on $(e_i,v,w)$ gives
$\tau'(\pi b_i,\pi hv,\pi hw)=0$. Varying the two test
arguments proves that the projection of $b_i$ on $U_i$ is zero.

For $j\ne i$, testing on $(e_i,e_j,R_i)$ shows that the
$H_i$ component of $b_j$ belongs to $U_i^\vee$. Indeed the
term involving $t'$ vanishes on $hR_i$, and the other axis
pairs trivially with it. Consequently all $b_j$ lie in $R$.
Testing now on $(e_i,H,H)$ yields
\[
                    \delta_i h^* B_i=c B_i
\]
on all of $H$. The radicals of these bilinear forms force
$hH_i=H_i$. Testing on $(e_i,e_j,H_i)$ for $i\ne j$ then
kills the whole $H_i$ component of $b_j$. Finally the triple
$(e_i,e_i,H_i)$ gives $2\delta_i B_i(b_i,h-)=0$. This proves
\eqref{eq:shifts}.

For $p=2$ arbitrary $b_i\in R_i$ work. Indeed $S$ and $S'$
are alternating in this characteristic, since all monomials
of \eqref{eq:cubic} use distinct coordinates. Terms involving
a shift on three distinct axes vanish because the shifts lie
in different $R_i$ and project to zero under $\pi$. A test
with two distinct axes and a vector of $H$ vanishes for the
same block reason. With one axis only the pairing condition
remains. This also verifies sufficiency in odd characteristic
with zero shifts.

\subsection{The stabilizer of each padding block}

Put $\sigma_i=c/\delta_i$ and let $J_i$ be the matrix of the
bilinear form on $Z_i$. In the order $U_i,Z_i,U_i^\vee$
the matrix of the restricted map has shape
\[
             \begin{pmatrix}
                 g_i&0&0\\ X_i&D_i&0\\ Y_i&F_i&G_i
             \end{pmatrix}.
\]
Here both $R_i$ and its internal radical are preserved. The
pairing condition forces
\[
 G_i=\sigma_i g_i^{-t},\qquad D_i^t J_i D_i=\sigma_i J_i .
\]
The second equation has $|I_i|$ solutions for the isometry
group $I_i$ of $J_i$, because scaling one half of the split
pairing realizes every multiplier. The matrix $X_i$ is free,
the mixed block gives $g_i^t F_i=-X_i^tJ_iD_i$, and the
remaining equation is
\[
           g_i^tY_i+Y_i^t g_i=-X_i^t J_i X_i .
\]
For odd $p$ the target is symmetric, and one may use half
its diagonal and choose one triangular part freely. For $p=2$
the target is alternating, hence has zero diagonal. The diagonal
of $g_i^tY_i$ is then free as well. Both cases are soluble.
Combining these choices with the shifts yields the exponent
\[
 f_i=z_i d_i+
 \begin{cases}
 d_i(d_i-1)/2 & p\ne2,\\
 d_i(d_i+1)/2+z_i+d_i & p=2 .
 \end{cases}
\]

For clarity, with $z_i=2a$ the isometry factors are
\[
 |I_i|=
 \begin{cases}
 \displaystyle\prod_{j=1}^a(p^j-1)(p^{j-1}+1)p^{2j-2}&p\ne2,\\[4pt]
 \displaystyle\prod_{j=1}^a(p^{2j}-1)p^{2j-1}&p=2.
 \end{cases}
\]
For an alternating pairing choose a nonzero first vector,
then any vector pairing to one, and continue on the perpendicular
space. For odd characteristic in a split space of dimension
$2j$ there are $(p^j-1)(p^{j-1}+1)$ nonzero isotropic vectors,
by counting pairs with zero dot product. Each has $p^{2j-2}$
isotropic partners pairing to one. To see this, interchange
the two halves if necessary and apply an invertible change
on the first half and its inverse transpose on the second to
make the first component a unit vector. A skew shear on the
second half kills the remaining orthogonal component. With
the first vector standard, the partner has one fixed coordinate
and one determined by isotropy. The quotient of the first
vector's perpendicular space by its span is visibly split,
and is isometric to the complement of the chosen pair.
Counting ordered hyperbolic bases proves the formula.

\begin{prop}\label{prop:number}
For one original comparison the number of similarities of
$S_P$ with $S_{P'}$ normalized on the red scalar slots is
\[
             (p-1)^{m+1+r+\epsilon}
                      \prod_{i=1}^r |I_i|\, p^{f_i},
       \qquad \epsilon=\begin{cases}0&p=2,\\1&p\ne2.\end{cases}
\]
\end{prop}
\begin{proof}
Lemma~\ref{lem:slots} contributes $(p-1)^{m+1}$. The $r$
axis scalars are free and the above count is independent of
their values. The only remaining parameter is $\beta$ from
Lemma~\ref{lem:power} for odd $p$. For odd $p$, if the final multiplier is $c$ the cubic multiplier is $c/\beta^{p-2}$. The block counts are independent of this change. All the block restrictions
were proved necessary and sufficient.
\end{proof}

\section{Counting actual isomorphisms}\label{sec:counts}

\subsection{The kernel of polarization}

The kernel of $\pol_{p+1}$ on degree-$(p+1)$ forms is exactly
the span of the monomials $x_i^p x_j$, including $i=j$.
Indeed evaluating the multilinear form on a list of basis
vectors of multiplicities $\alpha_i$ recovers the coefficient
of $x^\alpha$ multiplied by $\prod_i\alpha_i!$. This vanishes
in $k$ precisely when an exponent is at least $p$, apart
from a vanishing coefficient. In degree $p+1$ the resulting
monomials have the indicated shape. They are distinct since
$p\ge2$.

Take a fixed similarity $A$ of $S_P$ with $S_{P'}$ of
multiplier $c$ over $k$. There is consequently a unique
$n\times n$ matrix $D$ over $k$ with
\begin{equation}\label{eq:defect}
             cP(x)-P'(Ax)=(\fr x)^t D x .
\end{equation}
The matrix $D$ is arbitrary as far as the next argument is
concerned. In particular there is no assumption that $D$
is symmetric in characteristic two.

\subsection{The four-column lift}

Reorder the variables as $w=(x,z,y)$ with $z=(u,v)$, and put
\[
 L_0=(I\ \ 0),\qquad
 J=\begin{pmatrix}0&I\\-I&0\end{pmatrix},\qquad
 M=\begin{pmatrix}
       0&L_0&I\\0&J&0\\-I&0&0
    \end{pmatrix}.
\]
Thus $F_P=P(x)+(\fr w)^t M w$.

\begin{lem}\label{lem:lift}
For fixed $A,c$ as above, exactly $p^{(5n^2+n)/2}$ rational
linear maps $g$ with $x'=Ax$ satisfy \eqref{eq:comp}.
They are all invertible of determinant $c^{2n}$.
\end{lem}
\begin{proof}
Since all entries are in the prime field, $\fr g=g$.
Comparing the formal coefficients in \eqref{eq:defect} gives
\begin{equation}\label{eq:blocks}
             g^t M g=c M+\operatorname{diag}(D,0,0).
\end{equation}
The right side is invertible, since the last row forces $x=0$
in its kernel, the middle row then forces $z=0$ and the first
forces $y=0$. Thus $g$ is invertible. On $x=0$ the two radicals
of the restricted matrix both equal the $y$ space. Preservation
up to $c$ implies the shape
\[
          x'=Ax,\qquad z'=Gx+Rz,\qquad y'=Bx+Ez+Ky .
\]
The $xy,zz,zx$ blocks give respectively
\[
           K=cA^{-t},\qquad R^tJR=cJ,\qquad E^t A=R^tJG .
\]
The $xz$ block simplifies to $A^t L_0 R=c L_0$, since
$A^t E=-G^tJR$. It follows first that the upper row of
blocks of $R$ is $(cA^{-t},0)$ and then from the symplectic
equation that
\[
            R=\begin{pmatrix}cA^{-t}&0\\ C&A\end{pmatrix},
                   \qquad (cA^{-t})^t C\ \text{is symmetric}.
\]
There are $p^{n(n+1)/2}$ choices of $C$. Given $R,G$ the
block $E$ is forced.

Write $G$ as a column of two blocks $G_1,G_2$. The only
remaining block in \eqref{eq:blocks} is
\begin{equation}\label{eq:last}
             A^tG_1+G^t JG+A^tB-B^tA=D .
\end{equation}
The image of $B\mapsto A^tB-B^tA$ is the space of alternating
matrices, and the kernel has dimension $n(n+1)/2$. This holds
also for $p=2$, when alternating requires a zero diagonal.
Since $G^t JG$ is alternating for every $G$, the condition
on $G_1$ is precisely that $A^tG_1$ belong to the coset of
$D$ modulo the alternating matrices. Choose $G_2$ freely.
After these choices the fiber of $B$ has the kernel size.
In particular, the apparent quadratic term in \eqref{eq:last}
does not change the count. Summing the free dimensions for
$C,G_1,G_2,B$ gives
\[
   \frac{n(n+1)}2+\frac{n(n-1)}2+n^2+\frac{n(n+1)}2
           =\frac{5n^2+n}{2}.
\]
The product of the diagonal block determinants of $g$ is
$c^{2n}$, as asserted.
\end{proof}

\subsection{The fiber formula}

\begin{thm}\label{thm:fiber}
Let $h$ be the number of original comparisons over $K$. The
number of $k$-isomorphisms of the two resulting hypersurfaces is
\[
 \boxed{\displaystyle
    h\, p^{(5n^2+n)/2+\sum_{i=1}^r f_i}
        (p-1)^{m+1+r+\epsilon}
                 \prod_{i=1}^r |I_i| .}
\]
The displayed factor multiplying $h$ is the common size of
each fiber of the recovery map.
\end{thm}
\begin{proof}
Every projective class has a unique representative with the
red scalar maps normalized to one. Its action on the intrinsic
$x$ quotient is therefore normalized exactly as in
Proposition~\ref{prop:number}. Each such action yields the
number of lifts in Lemma~\ref{lem:lift}. Distinct normalized
lifts give distinct isomorphisms by Lemma~\ref{lem:ambient}.
All choices are independent of the original comparison.
\end{proof}

Taking identical inputs computes the ratio of the abstract
automorphism count over $k$ to the stabilizer order of the tensor
under the original three groups. The parameters and the
bit length of this ratio are polynomially bounded in the input
length at fixed $p$. This completes Theorem~\ref{thm:main}.

\begin{cor}
Over $\F_3$, every rational ambient linear similarity between
two constructed forms has determinant one.
\end{cor}
\begin{proof}
Each multiplier belongs to $\F_3^\times$, so $c^{2n}=1$.
\end{proof}

The count and this corollary apply over the prime field.
Over a larger field one must retain the entrywise Frobenius
on the left matrix in \eqref{eq:blocks}. The marking in
Lemma~\ref{lem:mark} controls the recovered diagram, without
requiring the auxiliary parameters of a geometric isomorphism
to be rational.

\section{A companion comparison of the gradient maps}
\label{sec:permutation}

The square identity in Section~\ref{sec:geometry} suggests a
different loss of information. An isomorphism of maps as
permutations retains all orbit lengths and admits arbitrary
relabelling. Requiring a linear coordinate change can restore
the full tensor problem. This holds even if one allows
independent affine changes of input and output. The proof will
also distinguish formal polynomial identities from identities
of functions, an important issue at degree $p$ over $k$.

\begin{thm}\label{thm:maps}
For the forms constructed in Theorem~\ref{thm:main}, any two
maps $B_P,B_{P'}$ of the same format are conjugate as
permutations on every finite extension field. The conjugacies
can be chosen compatibly with embeddings of these fields.
Over $k$, each of the following comparisons is equivalent to
the original tensor problem.
\begin{enumerate}[label=(\alph*)]
\item There is a linear conjugacy of the maps as polynomial maps.
\item There are independent invertible affine changes of source
and target taking one map to the other as a function on $k^{4n}$.
\end{enumerate}
Consequently the intermediate tests of formal affine equivalence
and linear conjugacy as functions have the same answer on
the constructed pairs.
\end{thm}

\subsection{Unrestricted permutation conjugacy}

For each perfect extension of $k$ define a matrix function
$T_P(z)$ as follows. At zero it is zero. Otherwise let $i$ be
the first nonzero coordinate of $z$ and set
\[
                  T_P(z)=-\nabla P(z^{[1/p]})\,e_i^t/z_i .
\]
It satisfies
\[
 T_P(\fr x)=T_P(x)^{[p]},\qquad
 T_P(\fr x)\fr x=-\nabla P(x).
\]
The first follows from the coefficients of $P$ being in $k$.
The second follows by cancelling the pivot coordinate, and
also holds at zero by homogeneity. Put
\[
         H_P(x,u,y,v)=(x,u,y+T_P(x)v,v).
\]
This shear is bijective. In the third coordinate of $H_P B_P$
we have
\[
 \nabla P(x)-\fr y+T_P(\fr x)(\fr x-\fr v)
                  =-\fr y-T_P(x)^{[p]}\fr v .
\]
All other coordinates are unchanged from $B_P$. Hence
$H_P B_P=B_0 H_P$. Since $B_0^2$ is a bijection on perfect
fields, these are permutations, and $H_{P'}^{-1}H_P$ is
the desired conjugacy. The construction is natural on the
category of perfect extension fields with embeddings. It does
not furnish a single polynomial shear in varying fields.

\subsection{The centroid in the higher degree}

For an $a$-linear form, a centroid element is an endomorphism
whose application in any one argument gives the same result
as its application in any other argument. Scalar maps always
have this property.

\begin{lem}\label{lem:highcentroid}
The centroid of $S_P$ for our encoding consists of scalars.
\end{lem}
\begin{proof}
For $p=2$ this is Lemma~\ref{lem:centroid}. For $p\ge3$ use
$V=k e\oplus W$ as in Lemma~\ref{lem:power}. Let $D$ be in
the centroid and let $\ell(w)$ be the scalar component of
$Dw$ for $w\in W$. Move $D$ between the first two $W$
arguments of a list with four $W$ arguments and $p-3$ copies
of $e$. Cancelling the factor $(p-2)!$ gives
\[
                  \ell(v)S(w,y,z)=\ell(w)S(v,y,z).
\]
A nonzero $\ell$ would put its kernel in the radical of $S$,
contrary to Proposition~\ref{prop:intrinsic} since $\dim W>1$.
Thus $DW\subseteq W$.

Next use $p-1$ copies of $e$ and two vectors of $W$. Moving
$D$ from $e$ to a $W$ argument gives zero, so the $W$
component of $De$ is in the radical of $S$. Thus $De=\alpha e$.
Finally apply the identity with $p-2$ copies of $e$ and three
vectors of $W$. It gives $S(Dv,w,z)=\alpha S(v,w,z)$.
The zero radical proves the result.
\end{proof}

\subsection{Differences recover the comparison}

For a function $f$ on a vector space write
$\Delta_h f(z)=f(z+h)-f(z)$. If $f$ is represented by a
polynomial of degree at most $p$, its $p$-fold difference is
independent of $z$ and is the full polarization of its
degree-$p$ part. To see this, expand the alternating sum over
subsets of the directions. Only monomials involving every
direction survive. The degree bound requires one occurrence
of each direction and no occurrence of $z$. This calculation
uses no division by a factorial. It is valid on a function
given only on $k$-points, since all evaluation points in the
difference formula are themselves $k$-points.

For $B_P$ the pure Frobenius terms disappear. The surviving
map has values in the $y$ output and is
\begin{equation}\label{eq:gradient}
           (x_1,\ldots,x_p)\longmapsto S_P(x_1,\ldots,x_p,-)
                             \quad\text{in }V^* ,
\end{equation}
where the $x_i$ are the $x$ components of the directions.
Indeed inserting a final argument $w$ in $S_P$ amounts to
taking the coefficient linear in the last direction variable,
which is the directional derivative paired with $w$. The
input radical of \eqref{eq:gradient} is exactly the subspace
$x=0$. Its output spans the full third block, since a vector
annihilating every output would be in the radical of $S_P$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:maps}]
Suppose two affine changes as in (b) exist. Write the relation
as $B_{P'}(Lz+a)=M B_P(z)+b$ with $L,M$ invertible. Additive
differences remove $a,b$. The induced maps on the input
quotient and the output span are invertible, say $A$ on $V$
and $D$ on $V^*$. Contracting against $Aw$ gives
\[
 S_{P'}(Ax_1,\ldots,Ax_p,Aw)
             =S_P(x_1,\ldots,x_p,D^t A w).
\]
The left side is symmetric. Hence $D^t A$ belongs to the
centroid of $S_P$. Lemma~\ref{lem:highcentroid} makes it a
nonzero scalar, giving the single similarity required in
Section~\ref{sec:reverse}. This recovers an original comparison.

Conversely the comparison of diagrams gives $A$ over $k$
with $P'(Ax)=P(x)$. The chain rule yields
$\nabla P'(Ax)=A^{-t}\nabla P(x)$. As all entries of $A$
are fixed by Frobenius, the transformation in \eqref{eq:easy}
conjugates $B_P$ to $B_{P'}$ as polynomial maps. This proves
(a), which immediately implies (b). The compatibility of the
permutation conjugacies was proved above.
\end{proof}

\subsection{The reverse reduction for maps}

For formal homogeneous maps of degree $p$, one can use the
vertex for the output dual, the vertex for the linear input
coordinates, and the symmetric-power multiplication maps on
the latter. The pullback of output linear forms is a linear
map into the degree-$p$ symmetric power. A common vertex for
the two coordinate spaces imposes conjugacy. Two independent
vertices allow independent changes. We spell out how to
modify the description for affine equivalence and for
functions on $k$-points.

For affine changes adjoin one coordinate and use the hyperplane
with last coordinate one as the original affine space. Preserving
the last coordinate covector is equivalent to an invertible
affine change on that hyperplane. Homogenize all outputs to
degree $p$, appending the $p$th power of the extra coordinate
as the last output. An equality of polynomials of degree at
most $p$ on dehomogenizing is equivalent to the corresponding
homogeneous equality since homogenization in fixed degree is
injective.

For function identities denote the extra coordinate by $t$.
In the input space of forms quotient the degree-$p$ piece by
the span of
\[
                        x_i^p-x_i t^{p-1}.
\]
These are precisely the relations. After setting $t=1$ their
subtraction reduces every individual degree to at most $p-1$,
and a polynomial of these individual degrees vanishing on the
whole grid is zero by successive univariate interpolation.
The span is invariant under affine changes over $k$ because
it is the kernel of evaluation. The quotient and the projection
to it are ordinary vertices and arrows, with the target change
forced by surjectivity. For linear comparisons add the
requirement that the point with original coordinates zero
and $t=1$ is fixed. This uses a pinned vector on the primal
space, linked to the dual by evaluation into a pinned line.
Proposition~\ref{prop:packing} applies in every case. Thus the
function interpretation as well as the formal interpretation
has a polynomial-size converse at fixed $p$ for the polynomial
input model. No truth table is supplied.

\section{Consequences and limits}

\subsection{Comparison within a common arithmetic class}

For each fixed format we can publish the dimension, the
equation template and every extension count before choosing
the tensor. The decision equivalence continues to hold on
this restricted set. A concrete example of the distinction
is supplied by a zero tensor and a nonzero decomposable tensor
of the same positive format. They are inequivalent over every
extension field. Their two hypersurfaces therefore remain
nonisomorphic geometrically, although all finite commutative
test algebras give naturally matching points. With $p=2$ both
are rational over $\F_2$. This gives examples without an
asymptotic count or a choice of hard instances.

In a different direction, the proof of
Theorem~\ref{thm:large} bounds the possible savings in
describing an equation from its arithmetic data alone. For
$N=8l$ and $M=l\binom{l+p-1}{p}$ there is a common arithmetic
class in which a complete invariant for geometric isomorphism
must take at least $p^{M-O_p(N^2\log N)}$ distinct values.
If encoded in binary strings of length at most $b$, this
requires
\[
                b\ge M\log_2 p-O_p(N^2\log N).
\]
This is a bound on the number of labels required, with no
claim about the time needed to construct a label. The comparison
also permits more tests than finite counts, since the point
functors themselves are naturally isomorphic on the indicated
categories.

\subsection{Which changes of hypotheses matter?}

The requirement that $p$ be fixed controls the output size
in the symmetric powers. The product in \eqref{eq:F} involves
the characteristic itself. Nothing in the argument yields
bounded output degree as the characteristic tends to infinity.
For odd $p$ the projection to the product of the two planes
has generic degree $p-1$, and the purely inseparable
parametrization has degree $p$. These statements alone give
no rational inverse. Finally, equality over every perfect
field in the pointwise construction is natural for maps of
fields. The choice of a first nonvanishing minor need not
vary regularly in a family. Extending those particular
bijections to arbitrary test algebras would contradict the
examples above.

\end{document}